\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.32in,textheight=9.04in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={The Stone-Weierstrass problem for non-separable C*-algebras},
  pdfauthor={Matthew Kennedy},
  pdfsubject={Operator algebras},
  pdfkeywords={Stone-Weierstrass problem, pure states, nuclear C*-algebras, irreducible representations}
}
\input{glyphtounicode}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\cont}{\mathfrak c}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\ca}{C^*}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\rootword}{\varnothing}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\id}{id}
\title[The Stone-Weierstrass problem for non-separable C*-algebras]
   {The Stone-Weierstrass problem for \\ non-separable C*-algebras}
\author{Matthew Kennedy}
\address{Department of Pure Mathematics, University of Waterloo \\ 200 University Avenue West \\ Waterloo, Ontario, N2L 3G1 \\ Canada}
\email{matt.kennedy@uwaterloo.ca}

\begin{document}

\begin{abstract}
We construct a proper unital inclusion of non-separable simple nuclear
$\ca$-algebras for which restriction is a bijection on pure states and on
irreducible representations on each Hilbert space. The provides a negative
resolution of the Stone-Weierstrass problem for non-separable $\ca$-algebras.

\end{abstract}
\maketitle
\section{Introduction}

Let $A$ be a $\ca$-subalgebra of a $\ca$-algebra $B$, and write $P(B)$ for
the pure state space of $B$. The Stone--Weierstrass problem, going back to
Kaplansky \cite{Kap}, asks whether $A=B$ whenever $A$ separates the points
of $P(B)\cup\{0\}$. For a unital inclusion it suffices to require that
distinct pure states of $B$ have distinct restrictions to $A$.

Zhang \cite[Theorem~1.2]{Zha} recently obtained an affirmative answer if
either $A$ or the Banach space $B/A$ is separable. We give a negative
answer in general, in ZFC. Both algebras in our example are simple and
nuclear.

For a Hilbert space $H$, let $\Irr(B,H)$ denote the set of irreducible
unital representations of $B$ on $H$, without passing to unitary
equivalence classes. Put $\cont=2^{\aleph_0}$.

\begin{theorem}\label{thm:main}
There is a proper unital inclusion $A\subsetneq B$ of simple nuclear
$\ca$-algebras with the following properties.
\begin{enumerate}
\item[\rm (i)] Restriction gives bijections
\[
 P(B)\longrightarrow P(A),\qquad
 \Irr(B,H)\longrightarrow\Irr(A,H)
\]
for every Hilbert space $H$. Each pure state of $A$ has a unique state extension to $B$.
\item[\rm (ii)] There are a projection $q\in B$ and states $t^+,t^-$ of $B$ such that
\[
 B=\ca(A,q),\qquad t^+|_A=t^-|_A,\qquad t^+(q)=1,\qquad t^-(q)=0 .
\]
\item[\rm (iii)] The norm densities of $A$, $B$ and $B/A$ are all $\cont$.
Every irreducible representation of either algebra has dimension $\cont$.
\end{enumerate}
\end{theorem}

In particular, $\dist(2q-1,A)=1$. Indeed, $(t^+-t^-)/2$ is a contractive
functional annihilating $A$ and taking the value $1$ at $2q-1$.

\subsection*{Idea of the construction}
We start with a separable inclusion $C\subset D$ and two projections $p,q$
such that $D=\ca(C,p)=\ca(C,q)$. Every irreducible representation of $D$
nonzero on $p$ has a companion which vanishes on $p$ and agrees with it on
$C$. In each such pair the two images of $p$ differ by a nonzero projection.
The difference of the images of $q$ has norm at most $\kappa=\sqrt{3}/2$.

A pair of regular representations agreeing on $C$ satisfies the same
bound for $q$ off one line $\C\zeta$. On this line $q$ acts as $1$ and
$0$, giving the two states of Theorem~\ref{thm:main}(ii).

For each irreducible pair we attach a copy of $C\subset D$, identifying
$p$ in the parent with $q$ in the child. Iterating gives a rooted tree.
The copies of $C$ generate $A$ and the copies of $D$ generate $B$.
The placement of $\C\zeta$ is crucial. At a given
pair the commutator with $p$ is measured on a multiplicity space $M$.
We identify $\C\zeta\otimes M^\perp$ with $M^\perp$, so only the part of
the tensor product orthogonal to this subspace contributes to the
estimate on $M$.

In an arbitrary representation there may be a further summand in $M$.
On it we obtain another representation of the entire tree. This gives
a recursion on commutants. Averaging the recursion proves nuclearity
and allows us to lift operators from the summands containing none of the
irreducible pairs. For a sum of two irreducible representations of $B$,
the lifting property and the bound $\kappa<1$ force the commutants of
$A$ and $B$ to coincide. An off-diagonal corner then gives the assertion
about pure states.

\subsection*{Conventions}
All representations are unital and all tensor products are spatial.
Inner products are linear in the first variable. We write $[S]$ for the
closed linear span of a set $S$ of vectors. For a pair $f=(f^+,f^-)$ of
operators on a Hilbert space $H$ and a projection $P$ on a Hilbert space
$K$, write
\[
 f[P]=f^+\otimes P+f^-\otimes(1-P)\quad\text{on }H\otimes K.
\]
For fixed $P$ this is a unital $*$-homomorphism in $f$.
\section{A separable inclusion}\label{sec:local}

Let $Y=\Z[1/2]$ with the discrete topology and let $\overline Y$ be its
one-point compactification. The group
\[
 \Gamma=\{t\mapsto 2^nt+r:n\in\Z,\ r\in Y\}
\]
acts transitively on $Y$ and fixes $\infty$. The stabilizer of $0$ is
generated by the dilation $a(t)=2t$. The only finite orbit of $a$ in $Y$
is $\{0\}$.

Let $S$ denote the unilateral shift on $\ell^2(\N_0)$ and put
$R=M_3(\ca(S))$, acting on $L=\C^3\otimes\ell^2(\N_0)$. Consider
\[
 C=R\otimes C_r^*(\Gamma)
 \ \subset\
 D=R\otimes\big(C(\overline Y)\rtimes_r\Gamma\big).
\]
Both algebras are separable and nuclear. Indeed, the Toeplitz algebra
is nuclear and $\Gamma$ is solvable, hence amenable.

We suppress identity tensor factors. Write $u_g$ for the canonical
unitaries and $b_y=1_{\{y\}}$ for $y\in Y$. Set $p=b_0$. Transitivity
gives $D=\ca(C,p)$. Evaluation at $\infty$ induces a retraction
$\theta:D\to C$ with $\theta(p)=0$. Every representation annihilating
$p$ factors through $\theta$, since it annihilates all the $b_y$ and
the full and reduced crossed products coincide.

\subsection{Two regular representations}
Define isometries from $\ell^2(\N_0)$ to $L$ by
\[
 v_+=\tfrac1{\sqrt2}(1,1,0)^t,\qquad
 v_0=\tfrac1{\sqrt2}(0,1,1)^t,\qquad
 v_-=\tfrac1{\sqrt2}(S,0,1)^t.
\]
Let $r_i=v_iv_i^*\in R$ for $i\in\{+,0,-\}$ and put
\[
 q=r_+p+r_-b_1+r_0(1-p-b_1),\qquad \xi=v_+\delta_0.
\]
Thus $q$ is a projection with $\theta(q)=r_0$. Recall that
$\kappa=\sqrt{3}/2$.

\begin{lemma}\label{lem:geometry}
We have $D=\ca(C,q)$ and $\norm{q-\theta(q)}=\kappa$. Moreover,
\[
 r_+\xi=\xi,\qquad r_-\xi=0,\qquad
 \norm{(r_+-r_-)|_{\xi^\perp}}=\kappa .
\]
\end{lemma}

\begin{proof}
For the standard matrix units in $R$ we have
$p=2\sum_{i=1}^3 E_{i1}qE_{2i}$, which proves the generation assertion.
The three columns satisfy
\[
 v_0^*v_+=v_0^*v_-=\tfrac12 1,\qquad v_+^*v_-=\tfrac12 S.
\]
For either sign, the planes spanned by $v_0\delta_n$ and
$v_\pm\delta_n$ are mutually orthogonal as $n$ varies. On each plane
the difference of the two rank-one projections has norm
$\sqrt{1-1/4}=\kappa$. Thus $\norm{r_\pm-r_0}=\kappa$, giving the
assertion about $q-\theta(q)$. For $r_+-r_-$ the same calculation
pairs $v_-\delta_n$ with $v_+\delta_{n+1}$. The only vector left
unpaired in the two orthonormal bases is $\xi$.
\end{proof}

Let $\sigma^\pm$ be the regular representations of $D$ at $c_+=0$ and
$c_-=1$ on $G=L\otimes\ell^2(\Gamma)$. They agree on $C$, where $R$
acts on the first factor and $\Gamma$ acts by left translation on the
second. For $f\in C(\overline Y)$ we have
\[
 \sigma^\pm(f)(\eta\otimes\delta_g)=f(g(c_\pm))\eta\otimes\delta_g.
\]
Set $\zeta=\xi\otimes\delta_{1_\Gamma}$ and $G^\circ=G\ominus\C\zeta$.

\begin{lemma}\label{lem:regular}
The representations $\sigma^\pm$ are faithful, and $\zeta$ is cyclic
for their common restriction to $C$. Both images of $q$ are nonzero
on $G^\circ$, and
\begin{equation}\label{eq:regular}
 \sigma^+(q)\zeta=\zeta,\qquad \sigma^-(q)\zeta=0,\qquad
 \norm{(\sigma^+(q)-\sigma^-(q))|_{G^\circ}}\le\kappa .
\end{equation}
\end{lemma}

\begin{proof}
For $d\in D_+$ the diagonal blocks of $\sigma^\pm(d)$ give the values
on $Y$ of the canonical expectation of $d$ in $C(\overline Y,R)$.
The expectation is faithful and $Y$ is dense in $\overline Y$, proving
faithfulness. Cyclicity follows from $\K(L)\subset R$ and the cyclicity
of $\delta_{1_\Gamma}$ for the left regular representation.

Only the identity in $\Gamma$ sends both $0$ and $1$ into $\{0,1\}$,
since every element is increasing and affine. On the identity block
we therefore compare $r_+$ with $r_-$, and on every other block at
least one of the two projections is $r_0$. Lemma~\ref{lem:geometry}
gives \eqref{eq:regular}. On the block indexed by translation by $2$,
both projections are $r_0$.
\end{proof}

\subsection{The irreducible pairs}
Let $(\pi_x^+:D\to\B(L_x))_{x\in X}$ represent the unitary equivalence
classes of irreducible representations of $D$ nonzero on $p$. Put
\[
 \alpha_x=\pi_x^+|_C,\qquad
 \pi_x^-=\alpha_x\theta,\qquad
 \pi_x=(\pi_x^+,\pi_x^-).
\]
For a representation $\rho:D\to\B(V)$ define the central projection
$z_\rho=\sum_{y\in Y}\rho(b_y)$ in $\rho(D)''$, with the sum taken in
the strong operator topology. Centrality follows from covariance.

\begin{lemma}\label{lem:pairs}
If $T:L_x\to z_\rho V$ intertwines $\alpha_x$ and $\rho|_C$, then it
intertwines $\pi_x^+$ and $\rho$. In particular, the $\alpha_x$ are
irreducible and pairwise inequivalent. None occurs in the common
representation of $C$ on $G$.
\end{lemma}

\begin{proof}
Every eigenvector of $\rho(u_a)$ in $z_\rho V$ belongs to $\rho(p)V$.
Indeed, the norms of its components in the spaces $\rho(b_y)V$ are
constant along the orbits of $a$, so only the component at $0$ can
be nonzero.

In $\pi_x^+$ we have $z_{\pi_x^+}=1$. The corner $pDp$ acts
irreducibly on $\pi_x^+(p)L_x$. It is generated by $Rp$ and the
central unitary $u_ap$, since $pu_gp=0$ for $g\notin\langle a\rangle$.
Consequently $\pi_x^+(u_a)$ acts by a scalar on $\pi_x^+(p)L_x$.
The eigenvector observation shows that $T$ maps this space into
$\rho(p)V$. By covariance it maps $\pi_x^+(b_y)L_x$ into $\rho(b_y)V$
for every $y$. These spaces span $L_x$, so $T$ intertwines $p$
and hence $D$.

Applying this to $\rho=\pi_{x'}^+$ gives the assertions about
irreducibility and inequivalence by Schur's lemma. On $G$ the unitary
implementing $a$ has no eigenvectors, since $a$ has infinite order.
\end{proof}

\begin{lemma}\label{lem:faithful}
The family $(\pi_x^+)_{x\in X}$ is faithful, $|X|=\cont$, and each
$L_x$ is infinite dimensional.
\end{lemma}

\begin{proof}
If every $\pi_x^+$ annihilates $d\in D$, then every irreducible
representation of $D$ annihilates $dDp$. Hence $dDp=0$. The translates
of $\sigma^+(p)G$ span $G$, so $\sigma^+(d)=0$ and $d=0$.

Write $2^{n(g)}$ for the slope of $g$. For each $\lambda\in\T$ the
automorphism fixing $R$ and $C(\overline Y)$ and sending
$u_g$ to $\lambda^{n(g)}u_g$ fixes $p$. Twisting any $\pi_x^+$ by
these automorphisms rotates the scalar on $\pi_x^+(p)L_x$ through
$\T$, giving $\cont$ inequivalent representations. Separability of
$D$ gives the reverse bound by counting pure states. Finally, the
spaces $\pi_x^+(b_y)L_x$ are nonzero mutually orthogonal translates of
$\pi_x^+(p)L_x$.
\end{proof}

\subsection{Multiplicity spaces}
Fix a unit vector $e_x\in\pi_x^+(p)L_x$ for each $x$. In any
representation $\rho$ of $D$ on $V$, realize the multiplicity space
of $\alpha_x$ as the subspace
\[
 M_x=\{Te_x:T\in\B(L_x,V),\ T\alpha_x(c)=\rho(c)T\ (c\in C)\}.
\]
By Schur's lemma, $T^*T'$ is scalar for any two such intertwiners.
Thus $\norm{Te_x}=\norm{T}$, so $M_x$ is closed, and $\eta\otimes Te_x\mapsto T\eta$
identifies $L_x\otimes M_x$ with the closed span of all copies of
$\alpha_x$. Under this identification $M_x$ itself is the subspace
$e_x\otimes M_x$. Its orthogonal complement in \emph{all} of $V$
will be denoted by $K_x$.

\begin{proposition}\label{prop:local}
The isotypic decomposition for the representations $\alpha_x$,
\begin{equation}\label{eq:local}
 V=V_*\oplus\bigoplus_{x\in X}L_x\otimes M_x,
\end{equation}
reduces $\rho(D)$. Here $V_*$ contains no copy of any $\alpha_x$.
There are projections $P_x$ on $M_x$ such that
\begin{equation}\label{eq:pair}
 \rho(d)|_{L_x\otimes M_x}=\pi_x(d)[P_x]\quad(d\in D),
 \qquad P_x=\rho(p)|_{M_x}.
\end{equation}
Both $M_x$ and $K_x$ reduce $\rho(C)'$ and $\rho(p)$. Moreover, if
$I_x=\{c\in C:\alpha_x(c)e_x=0\}$, then
\begin{equation}\label{eq:slice}
 K_x=[\rho(I_x)^*V].
\end{equation}
\end{proposition}

\begin{proof}
On $L_x\otimes M_x$ the projection $z_\rho$ has the form $1\otimes P_x$
since it commutes with $\rho(C)$. By Lemma~\ref{lem:pairs} the copies
of $\alpha_x$ in $z_\rho V$ carry $\pi_x^+$. On $(1-z_\rho)V$ the
representation factors through $\theta$, so the remaining copies
carry $\pi_x^-$. This proves reduction and the first formula in
\eqref{eq:pair}. The second follows from $\pi_x^+(p)e_x=e_x$ and
$\pi_x^-(p)=0$. The assertion about $\rho(C)'$ follows from its
action by operators of the form $1\otimes T_x$ on $L_x\otimes M_x$.

For \eqref{eq:slice}, $M_x$ is annihilated by $\rho(I_x)$. Conversely,
if $\rho(I_x)v=0$, the map $\alpha_x(c)e_x\mapsto\rho(c)v$ defines a
bounded intertwiner. Indeed, $c+I_x\mapsto\alpha_x(c)e_x$ is a Banach
space isomorphism of $C/I_x$ onto $L_x$ by Kadison's transitivity
theorem \cite{Kad} and the open mapping theorem. Thus $v\in M_x$.
Taking orthogonal complements proves the formula.
\end{proof}
\section{The tree of inclusions}\label{sec:tree}

We construct two representations $d\mapsto d^\pm$ of $D$ on a Hilbert
space $H$ containing $G$. They extend $\sigma^\pm$ and agree on $C$.
For each $x$ the next copy of the tree will act on $H\otimes K_x$,
with $\zeta\otimes v$ identified with $v\in K_x$. The remaining part of the
tensor product must then be $M_x$. With $H^\circ=H\ominus\C\zeta$, we require
\begin{equation}\label{eq:spaces}
 H=G\oplus\bigoplus_{x\in X}L_x\otimes M_x,\qquad
 M_x=H^\circ\otimes K_x,\qquad
 K_x=H\ominus(e_x\otimes M_x).
\end{equation}

For $d\in D$ we write $(d^+,d^-)$ for its two images. Put
$Q_x^\pm=p^\pm|_{K_x}$ and
$q^\circ=(q^+|_{H^\circ},q^-|_{H^\circ})$.
The relation identifying the child's $q$ with the parent's $p$
determines the action on each $M_x$. Indeed, $q[Q_x^\pm]$ already
acts as $Q_x^\pm$ on $\C\zeta\otimes K_x$ by \eqref{eq:regular}.
On $H^\circ\otimes K_x$ it must act as $p^\pm|_{M_x}$. In view of
\eqref{eq:pair} the required equations are
\begin{equation}\label{eq:actions}
 d^\pm=\sigma^\pm(d)\oplus\bigoplus_{x\in X}\pi_x(d)[P_x^\pm],
 \qquad P_x^\pm=q^\circ[Q_x^\pm].
\end{equation}

\begin{lemma}\label{lem:model}
Equations \eqref{eq:spaces} and \eqref{eq:actions} admit a solution
with $[C\zeta]=G$. For this solution the two representations are
faithful, agree on $C$, and satisfy
\begin{equation}\label{eq:angle}
 q^+\zeta=\zeta,\qquad q^-\zeta=0,\qquad
 \norm{(q^+-q^-)|_{H^\circ}}\le\kappa .
\end{equation}
\end{lemma}

\begin{proof}
Start with $H_0=G$, $M_{x,0}=0$, $K_{x,0}=G$ and
$d_0^\pm=\sigma^\pm(d)$. Given the $n$th stage, let $H_n^\circ=H_n\ominus
\C\zeta$ and let $q_n^\circ$ denote the pair of restrictions to
$H_n^\circ$. Define
\[
\begin{aligned}
 M_{x,n+1}&=H_n^\circ\otimes K_{x,n},&
 P_{x,n+1}^\pm&=q_n^\circ[p_n^\pm|_{K_{x,n}}],\\
 H_{n+1}&=G\oplus\bigoplus_x L_x\otimes M_{x,n+1},&
 K_{x,n+1}&=H_{n+1}\ominus(e_x\otimes M_{x,n+1}).
\end{aligned}
\]
On $H_{n+1}$ set
\[
 d_{n+1}^\pm=\sigma^\pm(d)\oplus\bigoplus_x\pi_x(d)[P_{x,n+1}^\pm].
\]
At every stage $\C\zeta$ reduces $q_n^\pm$ by \eqref{eq:regular},
and $e_x\otimes M_{x,n}$ reduces $p_n^\pm$ since
$\pi_x^+(p)e_x=e_x$ and $\pi_x^-(p)=0$. This justifies both restrictions.

The inclusion of $G$ as the first summand starts an increasing sequence
of spaces with compatible actions. To see the induction step, the
inclusions $H_{n-1}^\circ\subset H_n^\circ$ and
$K_{x,n-1}\subset K_{x,n}$ give $M_{x,n}\subset M_{x,n+1}$. The
resulting inclusion of $H_n$ in $H_{n+1}$ preserves the distinguished
subspaces $e_x\otimes M_{x,n}$ and their orthogonal complements.
The formula for $P_{x,n+1}^\pm$ restricts to $P_{x,n}^\pm$ on $M_{x,n}$,
so the representations extend those at the preceding stage.

Take closed unions. The projections onto the distinguished subspaces
are compatible, so $K_x=H\ominus(e_x\otimes M_x)$. Approximating
both factors of an elementary tensor at a common stage gives
$M_x=H^\circ\otimes K_x$. This proves \eqref{eq:spaces} and
\eqref{eq:actions}. The actions of $C$ agree because
$\pi_x^+|_C=\pi_x^-|_C$. Lemmas~\ref{lem:regular} and \ref{lem:pairs}
give faithfulness, $[C\zeta]=G$ and the identification of the $M_x$
with the multiplicity spaces of Proposition~\ref{prop:local}.

Finally \eqref{eq:angle} holds on $G$ by \eqref{eq:regular}. On
$L_x\otimes M_x$ the difference $q^+-q^-$ is
\[
 \pi_x^+(q-\theta(q))\otimes(P_x^+-P_x^-).
\]
The first factor has norm at most $\kappa$ by Lemma~\ref{lem:geometry}
and the second has norm at most one.
\end{proof}

Identify $D$ with its image in $\B(H)\oplus\B(H)$. For each $x$,
\eqref{eq:spaces} gives a unitary $U_x:H\otimes K_x\to H$ determined by
\[
 U_x(\zeta\otimes v)=v,\qquad
 U_x(\eta\otimes v)=e_x\otimes\eta\otimes v
 \quad(\eta\in H^\circ,\ v\in K_x).
\]
Define a unital $*$-endomorphism $j_x$ of $\B(H)\oplus\B(H)$ by
\[
 j_x(f)^\pm=U_x f[Q_x^\pm]U_x^* .
\]
Each $j_x$ is injective since $Q_x^\pm$ has nonzero range and
kernel already on $G$. It preserves diagonal pairs. By construction,
\begin{equation}\label{eq:edge}
 j_x(q)=p\qquad(x\in X).
\end{equation}
Indeed, in coordinate $\pm$ both sides equal $Q_x^\pm$ on $K_x$
and $P_x^\pm$ on $M_x$.

Let $X^{<\omega}$ be the tree of finite words in $X$, with root
$\rootword$. Put $j_{\rootword}=\id$ and $j_{wx}=j_w\circ j_x$.
Define
\begin{equation}\label{eq:algebras}
 A=\ca\big(j_w(C):w\in X^{<\omega}\big),\qquad
 B=\ca\big(j_w(D):w\in X^{<\omega}\big).
\end{equation}
Both algebras are invariant under each $j_x$. Every element of $A$
is diagonal, and we use $a$ for the common action of $a\in A$ on $H$.

\begin{proposition}\label{prop:proper}
We have $A\subsetneq B=\ca(A,p)=\ca(A,q)$ and $[A\zeta]=H$.
The vector states $t^\pm(f)=\ip{f^\pm\zeta}{\zeta}$ on $B$ agree on $A$
and satisfy $t^+(q)=1$ and $t^-(q)=0$. Moreover,
\[
 \dim H=\dens A=\dens B=\dens(B/A)=\cont .
\]
\end{proposition}

\begin{proof}
The root algebra is generated by $C$ and either projection.
Each $j_{wx}(D)$ is generated by $j_{wx}(C)$ and
$j_{wx}(q)=j_w(p)$. Induction gives $B=\ca(A,p)$, hence $B=\ca(A,q)$ since $p\in\ca(C,q)$. The statements about $t^\pm$ follow from diagonality
and \eqref{eq:angle}, proving properness.

We have $G=[C\zeta]\subset[A\zeta]$. Suppose $H_n\subset[A\zeta]$.
For $v\in K_{x,n}$ and $a\in A$ we have
\[
 U_x(a\zeta\otimes v)=j_x(a)v\in[A\zeta].
\]
It follows that $[A\zeta]$ contains
$U_x(H_n^\circ\otimes K_{x,n})=e_x\otimes M_{x,n+1}$.
Acting by $C$ gives $L_x\otimes M_{x,n+1}$ for every $x$,
which completes the induction.

Since $|X|=\cont$ and each $L_x$ is separable, $\dim H_1=\cont$.
On the other hand \eqref{eq:algebras} bounds the densities of $A$
and $B$ by $\cont$, so cyclicity gives equality throughout
$\cont\le\dim H\le\dens A\le\dens B\le\cont$.
Finally, the bounded map
\[
 B/A\longrightarrow H,\qquad f+A\longmapsto(f^+-f^-)\zeta
\]
has dense range since it sends $aq+A$ to $a\zeta$ for $a\in A$.
This proves the assertion about $B/A$.
\end{proof}
\section{Commutants as fixed point algebras}\label{sec:commutants}

\subsection{The action of a branch}
Fix a representation $\rho:B\to\B(V)$. Apply
Proposition~\ref{prop:local} to $\rho|_D$, and put $Q_x=\rho(p)|_{K_x}$.
We first identify the part of the representation $\rho\circ j_x$
generated by $K_x$. We use \eqref{eq:slice} to transfer a compression identity to $\rho$.

\begin{lemma}\label{lem:branch}
For each $x$ there is an isometry $W_x:H\otimes K_x\to V$ such that
\begin{equation}\label{eq:isometry}
 \rho(j_x(f))W_x=W_x f[Q_x],\qquad
 W_x(a\zeta\otimes v)=\rho(j_x(a))v
\end{equation}
for $f\in B$, $a\in A$ and $v\in K_x$. Its range is both
$[\rho(j_x(A))K_x]$ and $[\rho(j_x(B))K_x]$.

Let $V_x$ be the orthogonal complement of this range and let
$\rho_x=(\rho\circ j_x)|_{V_x}$. Identifying the range by $W_x$, we have
\begin{equation}\label{eq:branch}
\begin{aligned}
 V&=(H\otimes K_x)\oplus V_x,&
 \rho(j_x(f))&=f[Q_x]\oplus\rho_x(f),\\
 M_x&=(H^\circ\otimes K_x)\oplus V_x,&
 P_x&=q^\circ[Q_x]\oplus\rho_x(q).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $f\in B$ put $d_f=t^+(f)p+t^-(f)(1-p)$. In each coordinate of the
concrete construction, $j_x(f)$ and $d_f$ have equal compressions to
the concrete $K_x$, since $U_x(\zeta\otimes v)=v$. It follows from
\eqref{eq:slice} that in $B$ we have
\[
 c\big(j_x(f)-d_f\big)c'^*=0\qquad(c,c'\in I_x).
\]
Apply $\rho$ and use \eqref{eq:slice} again. With $P_{K_x}$ denoting
the orthogonal projection onto $K_x$ in $V$, we obtain
\begin{equation}\label{eq:compression}
 P_{K_x}\rho(j_x(f))|_{K_x}=t^+(f)Q_x+t^-(f)(1-Q_x).
\end{equation}
The right side is also the compression of $f[Q_x]$ to $\zeta\otimes K_x$.

Applying \eqref{eq:compression} to $g^*f$ shows that the assignment
\[
 f[Q_x](\zeta\otimes v)\longmapsto\rho(j_x(f))v
 \qquad(f\in B,\ v\in K_x)
\]
preserves inner products. For $f\in A$ alone the vectors on the left span a dense
subspace by Proposition~\ref{prop:proper} and
the identity $a[Q_x]=a\otimes1$ for $a\in A$. Thus the assignment
extends to an isometry $W_x$ with both stated range descriptions.
Left multiplication gives the intertwining relation in
\eqref{eq:isometry}. In particular $V_x$ reduces $\rho\circ j_x$.
Since $W_x(\zeta\otimes v)=v$, taking the complement of $K_x$ gives the
second decomposition of spaces in \eqref{eq:branch}. Evaluating the
first line at $q$ and using $j_x(q)=p$ gives the formula for $P_x$.
\end{proof}

\subsection{The endomorphism}
Start with $(\rho_{\rootword},V_{\rootword})=(\rho,V)$.
At each word $w$ apply Lemma~\ref{lem:branch} to $\rho_w$.
Write $M_{w,x},K_{w,x},P_{w,x},Q_{w,x}$ and $V_{w,*}$ for the
corresponding spaces and projections. The representation passed to
the child $wx$ is the restriction of $\rho_w\circ j_x$ to
\[
 V_{wx}=V_w\ominus[\rho_w(j_x(A))K_{w,x}].
\]
We denote it by $\rho_{wx}$ and omit zero summands. The two
decompositions used below are
\begin{equation}\label{eq:two}
 V_w=V_{w,*}\oplus\bigoplus_x L_x\otimes M_{w,x},\qquad
 M_{w,x}=(H^\circ\otimes K_{w,x})\oplus V_{wx}.
\end{equation}

For $E=C,D$ let $\M_E$ be the von Neumann algebra of bounded families
\[
 \M_E=\prod_{w\in X^{<\omega}}\rho_w(E)'.
\]
If $T\in\M_C$, then $T_w$ acts as $1_{L_x}\otimes T_{w,x}$ on
$L_x\otimes M_{w,x}$. Thus $T_{w,x}$ acts on $M_{w,x}$, while the
coordinate $T_{wx}$ acts on $V_{wx}$. Define $\Phi(T)_w$ to agree
with $T_w$ on $V_{w,*}$ and set
\begin{equation}\label{eq:Phi}
 \Phi(T)_w|_{L_x\otimes M_{w,x}}
 =1_{L_x}\otimes\big((1_{H^\circ}\otimes T_w|_{K_{w,x}})
                       \oplus T_{wx}\big).
\end{equation}
In other words, the action on $K_{w,x}$ determines the action on the
tensor product in the second decomposition of \eqref{eq:two}, and the
next coordinate supplies the action on its complement.

\begin{proposition}\label{prop:fixed}
The map $\Phi$ is a normal unital $*$-endomorphism of $\M_C$ leaving
$\M_D$ invariant. Evaluation at the root gives compatible isomorphisms
\begin{equation}\label{eq:fixedalgebras}
 \M_C^\Phi\cong\rho(A)',\qquad \M_D^\Phi\cong\rho(B)'.
\end{equation}
\end{proposition}

\begin{proof}
Every $K_{w,x}$ reduces $\rho_w(C)'$ by Proposition~\ref{prop:local}.
Thus \eqref{eq:Phi} defines a normal unital $*$-endomorphism by direct
sums and amplifications of normal representations of the coordinates.
For $T\in\M_D$, $T_w|_{K_{w,x}}$ commutes with $Q_{w,x}$ and $T_{wx}$
commutes with $\rho_{wx}(q)$. Hence the operator in parentheses in
\eqref{eq:Phi} commutes with
\[
 P_{w,x}=q^\circ[Q_{w,x}]\oplus\rho_{wx}(q).
\]
By \eqref{eq:pair} this gives invariance of $\M_D$.

Restoring $\C\zeta\otimes K_{w,x}=K_{w,x}$ in \eqref{eq:Phi} shows
that $\Phi(T)=T$ is equivalent to the equations
\begin{equation}\label{eq:fixed}
 T_w=(1_H\otimes T_w|_{K_{w,x}})\oplus T_{wx}
 \quad\text{on }V_w=(H\otimes K_{w,x})\oplus V_{wx}
\end{equation}
for every $w,x$. On the same decomposition we have
$\rho_w(j_x(f))=f[Q_{w,x}]\oplus\rho_{wx}(f)$.

Take $(E,F)=(C,A)$ or $(D,B)$ and let $T\in\M_E^\Phi$. For $f\in F$
the first blocks of $T_w$ and $\rho_w(j_x(f))$ commute. For $F=A$ this
follows from diagonality, and for $F=B$ from commutation with $Q_{w,x}$.
Thus $[T_w,\rho_w(j_x(f))]=0$ if and only if
$[T_{wx},\rho_{wx}(f)]=0$. Starting with $T_w\in\rho_w(E)'$ for all $w$
and inducting on the length of $v$ gives commutation with
$\rho_w(j_v(E))$ for every $w,v$. In particular $T_{\rootword}\in\rho(F)'$.

Conversely, start with $T_{\rootword}\in\rho(F)'$. Given
$T_w\in\rho_w(F)'$, both $T_w$ and its adjoint preserve $K_{w,x}$ and
therefore the space generated by $K_{w,x}$ under $\rho_w(j_x(A))$.
By \eqref{eq:isometry}, on this space $T_w$ sends $a\zeta\otimes v$
to $a\zeta\otimes T_wv$ for $a\in A$ and $v\in K_{w,x}$.
Cyclicity gives the first block of \eqref{eq:fixed}. Restriction to
$V_{wx}$ gives $T_{wx}\in\rho_{wx}(F)'$. This constructs the unique
fixed family with the prescribed root, and its norm is the norm of
the root operator.
\end{proof}

\begin{corollary}\label{cor:average}
Both fixed point algebras in \eqref{eq:fixedalgebras} are ranges of
conditional expectations from the respective products. For every
word $w$, the subspace $V_{w,*}$ reduces $\rho(B)'$ and restriction
gives a surjective $*$-homomorphism
\begin{equation}\label{eq:lift}
 \rho(B)'\longrightarrow\big(\rho_w(D)|_{V_{w,*}}\big)'.
\end{equation}
\end{corollary}

\begin{proof}
Put $\mathcal E_n=n^{-1}\sum_{k=0}^{n-1}\Phi^k$ on $\M_C$. By
compactness of the product of the relevant ultraweakly compact balls
there is a point-ultraweak cluster point $\mathcal E$ of these maps.
It is unital and completely positive. Since $\Phi$ is normal and
$\norm{\Phi\mathcal E_n-\mathcal E_n}=\norm{\Phi^n-\id}/n\le 2/n$,
we have $\Phi\mathcal E=\mathcal E$. The means fix every fixed point
and preserve $\M_D$, so $\mathcal E$ gives both expectations.

By \eqref{eq:fixed}, every coordinate of a fixed family is a restriction
of its root operator. This gives reduction and the map in \eqref{eq:lift}.
Place a prescribed element of the commutant on the right of
\eqref{eq:lift} on $V_{w,*}$ and zero on the other summands and at
all other coordinates. This defines an element of $\M_D$, since
$V_{w,*}$ reduces $\rho_w(D)$. Every iterate of $\Phi$ leaves this
block unchanged. Applying $\mathcal E$ and evaluating at the root
gives the required lift.
\end{proof}
\section{Nuclearity, separation and simplicity}\label{sec:proof}

We apply the description of the commutants in three ways. The
expectations give nuclearity. The surjectivity in \eqref{eq:lift}
allows us to control the summands $V_{w,*}$ in the proof of separation
and to detect ideals of $B$ at the root.

\begin{proposition}\label{prop:nuclear}
The algebras $A$ and $B$ are nuclear.
\end{proposition}

\begin{proof}
We use the characterization of nuclearity by injectivity of the bidual
and the equivalence of injectivity for a von Neumann algebra and its
commutant \cite[Proposition~8.5 and Theorem~8.16]{Pis}.

Fix a representation $\rho$ of $B$. For $E=C,D$ the algebra $E^{**}$
is injective, and $\rho_w(E)''$ is isomorphic to a central summand
of $E^{**}$. Thus $\rho_w(E)'$ is injective. Products of injective
von Neumann algebras are injective by coordinatewise extension of
completely positive maps. It follows from Corollary~\ref{cor:average}
and Proposition~\ref{prop:fixed} that $\rho(A)'$ and $\rho(B)'$ are
injective.

Take $\rho$ to be the universal representation of $B$. Then
$\rho(B)''=B^{**}$ and $\rho(A)''=A^{**}$. Indeed, by Hahn--Banach
the inclusion induces an isometric normal $*$-homomorphism
$A^{**}\to B^{**}$ with range the ultraweak closure of $A$.
Both biduals are therefore injective.
\end{proof}

\begin{proposition}\label{prop:separate}
For a representation $\rho$ of $B$, if $\dim\rho(B)'<\infty$, then $\rho(A)'=\rho(B)'$.
\end{proposition}

\begin{proof}
By \eqref{eq:lift}, the commutant of $\rho_w(D)$ on $V_{w,*}$ is
finite dimensional. Decomposing its identity into minimal projections gives a finite direct sum of irreducible representations of $D$. Each
annihilates $p$, since otherwise its restriction to $C$ would give a
copy of some $\alpha_x$ in $V_{w,*}$. Thus $\rho_w(p)$ vanishes there
and $\rho_w(q)$ agrees there with $\rho_w(\theta(q))$.

Take $T\in\M_C^\Phi$ and set
\[
 \delta_w(d)=[\rho_w(d),T_w]\quad(d\in D),\qquad
 \Delta=\sup_w\norm{\delta_w(p)}\le 2\norm{T}.
\]
Both $\delta_w(p)$ and $\delta_w(q)$ vanish on $V_{w,*}$. On each
remaining summand \eqref{eq:pair} gives
\[
 \delta_w(d)|_{L_x\otimes M_{w,x}}
 =\pi_x^+(d-\theta(d))\otimes[P_{w,x},T_{w,x}].
\]
The first factor is a nonzero projection for $d=p$ and has norm at
most $\kappa$ for $d=q$ by Lemma~\ref{lem:geometry}. Hence
\begin{equation}\label{eq:compare}
 \norm{\delta_w(p)}=\sup_x\norm{[P_{w,x},T_{w,x}]},\qquad
 \norm{\delta_w(q)}\le\kappa\norm{\delta_w(p)}.
\end{equation}

We now compute the commutator on $M_{w,x}$ using the second
decomposition in \eqref{eq:two}. Put $q_\circ^\pm=q^\pm|_{H^\circ}$.
By \eqref{eq:branch} and the fixed point equation \eqref{eq:Phi},
\begin{align*}
 P_{w,x}&=q^\circ[Q_{w,x}]\oplus\rho_{wx}(q),\\
 T_{w,x}&=(1_{H^\circ}\otimes T_w|_{K_{w,x}})\oplus T_{wx}.
\end{align*}
Consequently
\begin{equation}\label{eq:contract}
 [P_{w,x},T_{w,x}]
 =\big((q_\circ^+-q_\circ^-)\otimes\delta_w(p)|_{K_{w,x}}\big)
       \oplus\delta_{wx}(q).
\end{equation}
The first block has norm at most $\kappa\Delta$ by \eqref{eq:angle}.
It is here that removing the line $\C\zeta$ is essential. The second
block has the same bound by \eqref{eq:compare} at $wx$. Taking suprema
in \eqref{eq:compare} and \eqref{eq:contract} gives
$\Delta\le\kappa\Delta$. Since $\kappa<1$, we have $\Delta=0$.
Thus each $T_w$ commutes with $\rho_w(D)$, as $D=\ca(C,p)$.
We have proved $\M_C^\Phi=\M_D^\Phi$, and the result follows from
\eqref{eq:fixedalgebras}.
\end{proof}

\begin{proposition}\label{prop:simple}
The algebra $B$ is simple. Its irreducible representations all have dimension $\cont$.
\end{proposition}

\begin{proof}
In any representation of $B$ on a nonzero space, each $K_x$ is
nonzero. Indeed, $M_x$ is the subspace $e_x\otimes M_x$ in
\eqref{eq:local} and $\dim L_x>1$. By Lemma~\ref{lem:regular} both
components of $q^\circ$ are nonzero already on $G^\circ$. It follows
from \eqref{eq:branch} that $P_x\ne0$ for every $x$. By \eqref{eq:pair}
the restriction to $D$ contains every $\pi_x^+$, so it is faithful by
Lemma~\ref{lem:faithful}.

Let $J$ be a proper closed ideal of $B$ and let $\eta:B\to B/J$ be
the quotient map. The preceding paragraph shows that $\eta|_D$ is
isometric. Hence $\eta^{**}$ is injective on $D^{**}\subset B^{**}$.

Realize $B^{**}$ in the universal representation $\rho$ of $B$ on
$V$. Let $e$ be the projection onto $V_{\rootword,*}$. By the
$C$-isotypic decomposition \eqref{eq:local}, $e$ is central in
$C^{**}$, and $e$ commutes with $D$ by Proposition~\ref{prop:local}.
In particular $e\in D^{**}$. On $eV$ the surjectivity in
\eqref{eq:lift} at the root gives
\[
 (eD^{**}e)'=\rho(B)'|_{eV}.
\]
Taking commutants on $eV$ yields $eD^{**}e=eB^{**}e$. Indeed, any
operator on $eV$ commuting with $\rho(B)'|_{eV}$ extends by zero to
an operator in $\rho(B)''$. For $h\in J$ we now have
\[
 eh^*he\in D^{**}\cap\ker\eta^{**}=\{0\},
\]
so $Je=0$.

Both concrete representations $f\mapsto f^\pm$ of $B$ occur in
$\rho$, since $\zeta$ is cyclic for each. Their copies of $\zeta$
belong to $eV$ because $[C\zeta]=G$ contains no $\alpha_x$.
Thus $J$ annihilates both cyclic vectors. As $J$ is an ideal, it
annihilates both representations. Their direct sum is faithful by
construction, so $J=0$.

By \eqref{eq:branch}, every nonzero representation of $B$ has dimension at
least $\dim H=\cont$, since $K_x\ne0$. For cyclic representations the
reverse bound follows from $\dens B=\cont$.\qedhere
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:separate}, every irreducible representation of
$B$ remains irreducible on $A$. The commutant of the direct sum of two
irreducible representations has dimension at most four. Applying the
same proposition to this sum and taking an off-diagonal corner shows
that every $A$-intertwiner between the two representations intertwines
$B$. In particular, two irreducible representations on the same
Hilbert space agreeing on $A$ coincide.

Pure states of $B$ restrict to pure states of $A$ by irreducibility.
If two pure states agree on $A$, the unitary between their restricted
GNS representations carrying one cyclic vector to the other also
intertwines $B$. Hence the states coincide. The extensions of a pure
state of $A$ form a nonempty weak$^*$ compact face of the state space
of $B$. Its extreme points are pure states of $B$, so there is at most one. By the Krein--Milman theorem the face is a singleton.

Given an irreducible representation of $A$ on a Hilbert space,
choose a unit vector and extend the associated pure state to $B$.
The extension is pure. Its GNS representation remains irreducible
on $A$, so the GNS vector is cyclic for $A$. The unitary matching
this vector with the chosen one transports the representation of $B$
back to the given Hilbert space and gives the desired extension.

By Proposition~\ref{prop:simple} every irreducible representation of $A$
is faithful and has dimension $\cont$. Thus $A$ is simple.
Propositions~\ref{prop:proper} and~\ref{prop:nuclear} complete the proof.\qedhere
\end{proof}
\subsection*{Use of AI}
ChatGPT Astra 6.3 was used to obtain these results and generate this document.

\end{document}